\IfFileExists{elsarticle.cls}{%
  \documentclass[final,3p]{elsarticle}% use [final,3p] to estimate the printed length%
  \newcommand{\elsfallback}{0}%
}{%
  \documentclass[12pt,a4paper]{article}%
  \newcommand{\elsfallback}{1}%
}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\SetCommentSty{textit}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\makeatletter
\ifnum\elsfallback=0
  \biboptions{sort&compress}
\fi
\ifnum\elsfallback=1
  \usepackage[margin=1in]{geometry}
  \usepackage{setspace}
  \newenvironment{frontmatter}{}{\maketitle\@abstractandkeywords}
  \renewenvironment{abstract}{\global\setbox1=\vbox\bgroup\noindent\textbf{Abstract.}\ }{\egroup}
  \newenvironment{keyword}{\global\setbox2=\vbox\bgroup\noindent\textit{Keywords:}\ }{\egroup}
  \newcommand{\@abstractandkeywords}{\par\box1\par\medskip\box2\par\bigskip}
  \newcommand{\sep}{; }
  \let\@origauthor\author
  \newcommand{\@authlist}{}
  \renewcommand{\author}[2][]{\g@addto@macro\@authlist{\and #2}\@origauthor{\@authlist}}
  \newcommand{\affiliation}[2][]{}
  \newcommand{\ead}[2][]{}
  \date{}
\fi
\makeatother

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\ilog}[1]{\log^{(#1)}}
\newcommand{\blk}{\beta}
\newcommand{\Vout}{V^{+}}
\newcommand{\Vin}{V^{-}}
\newcommand{\Vnew}{V^{\circ}}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\Test}{\textsc{Test}}
\newcommand{\Match}{\textsc{Match}}
\newcommand{\odd}{\operatorname{odd}}

\begin{document}

\begin{frontmatter}
\title{Maximum Matching in $O(n\log^{(k)}n)$ Bits and Polynomial Time for Every Fixed $k$}

\author[a]{Naohito Matsumoto}
\author[a]{Masashi Kiyomi}
\affiliation[a]{organization={Seikei University}}

\begin{abstract}
We consider computing a maximum matching of an undirected graph with $n$ vertices when the input is given in read-only memory and the output is written to write-only memory. Standard implementations of augmenting-path algorithms store the current matching explicitly and use $\Theta(n\log n)$ bits of working space. We show that a maximum matching can be computed in polynomial time using $O(n\log\log n)$ bits, in polynomial time using $O(n\ilog{k}n)$ bits for every constant $k$, where $\ilog{k}$ is the $k$-fold iterated logarithm, and in $n^{O(\log^*n)}$ time using $O(n)$ bits. This holds for general graphs with an arbitrary number of edges; to the best of our knowledge, no such algorithm was previously known for dense graphs, even bipartite ones. The algorithm stores, for each vertex, only the block of its partner with respect to a partition of the vertices into blocks, and recovers the matching on demand by solving small matching problems recursively. Using the Tutte--Berge formula, we show how to decide whether a matching is maximum with $O(n)$ additional bits, and we recover an augmenting path by repeatedly applying this test to induced subgraphs.
\end{abstract}

\end{frontmatter}

\section{Introduction}

We study the \emph{read-only memory} model, which is widely used for space-efficient graph algorithms~\cite{AIKKOOSTU14,BCRS18,EHK15}. An undirected graph $G=(V,E)$ with $V=\{v_1,\dots,v_n\}$ is stored in read-only memory, and one can test whether $\{u,w\}\in E$ for given $u,w\in V$ in constant time (for example, $G$ is given by its adjacency matrix). The output is written to write-only memory, and the space complexity is the number of bits of read-write working memory. Time is measured on a word RAM with words of $\Theta(\log n)$ bits.

Standard implementations of augmenting-path algorithms for maximum matching, such as the Hopcroft--Karp algorithm~\cite{HK73} for bipartite graphs and the algorithms of Edmonds~\cite{Edm65} and of Micali and Vazirani~\cite{MV80} for general graphs, store the current matching explicitly and thus use $\Theta(n\log n)$ bits. The space complexity of bipartite matching has attracted much attention recently. Bipartite matching is in quasi-NC~\cite{FGT16} and, by a recent breakthrough, in NC~\cite{CGGRT26}, which gives polylogarithmic space but quasi-polynomial time. Agarwala and Mertz~\cite{AM25} showed that it can be computed in catalytic logspace with a polynomial time bound, and noted that no polynomial-time algorithm using $n^{1-\Omega(1)}$ space is known, even with additional resources such as randomness or nondeterminism. Chakraborty, Datta, Kusre, Mukhopadhyay and Sinhababu~\cite{CDKMS26} extended this to general graphs, showing that a maximum matching can be constructed in catalytic logspace with a polynomial time bound. In both results the catalytic memory has polynomial size. For planar bipartite graphs, a polynomial-time algorithm with $O(n^{1/2+\varepsilon})$ space is known for deciding whether a perfect matching exists and constructing one~\cite{CT15}. Many basic graph problems, such as depth-first search and breadth-first search, have been solved in $O(n)$ or $O(n\log\log n)$ bits~\cite{AIKKOOSTU14,BCRS18,EHK15}.

In the catalytic space model, Gajulapalli~\cite{Gaj26} independently obtained a deterministic polynomial-time algorithm for minimum-cost maximum matching in general graphs with polynomially bounded integer costs, using an algebraic approach based on Pfaffians. It uses $O_k(\log n)$ ordinary work bits and $O_k(n\log^{(k)}n+D(G))$ catalytic bits for every fixed $k\ge1$, where $D(G)=\sum_{v\in V}\log(\deg(v)+1)$. Since catalytic memory can be used as ordinary memory, this gives $O_k(n\log^{(k)}n)$ bits of ordinary working space for graphs with $O(n)$ edges, even with costs. Our algorithm is combinatorial and achieves this bound for unweighted matching without any restriction on the number of edges; for dense graphs, $D(G)$ can be $\Theta(n\log n)$. To the best of our knowledge, no previous polynomial-time algorithm in the read-only input model used $o(n\log n)$ bits of working space for maximum matching on arbitrary bipartite graphs.

We show that a maximum matching can be computed in polynomial time using $O(n\log\log n)$ bits, even for general graphs. More generally, we obtain the following trade-off between the running time and the working space. Here $h$ is the depth of a recursion, and $b_1,\dots,b_h$ control how much the instances shrink at its levels.

\begin{theorem}\label{thm:main}
Let $1\le h\le\lceil\log n\rceil$ and $2\le b_1,\dots,b_h\le n$ be integers, and let $B_0=1$ and $B_i=b_1\times b_2\times\cdots\times b_i$ for $i\ge1$. A maximum matching of an undirected graph with $n$ vertices can be computed in $n^{O(h)}$ time using
\[
2\sum_{i=1}^{h}\Bigl\lceil\frac{n}{B_{i-1}}\Bigr\rceil\lceil\log(b_i+1)\rceil+O\Bigl(\sum_{i=0}^{h}\Bigl\lceil\frac{n}{B_i}\Bigr\rceil\Bigr)+\Bigl\lceil\frac{n}{B_h}\Bigr\rceil\lceil\log n\rceil+O(h\log n)
\]
bits, where the constants in the $O$-notation do not depend on $h$ or the $b_i$.
\end{theorem}

The parameters $b_i$ may depend on $n$. Choosing them as suitable functions of $n$ gives the following bounds.

\begin{corollary}\label{cor:main}
A maximum matching of an undirected graph with $n$ vertices can be computed
\begin{enumerate}[label=(\roman*),nosep]
\item in polynomial time using $2n\log\log n+O(n)$ bits;
\item in $n^{O(k)}$ time using $2n\ilog{k}n+O(kn)$ bits, for every constant $k\ge2$;
\item in $n^{O(\log^*n)}$ time using $O(n)$ bits.
\end{enumerate}
\end{corollary}

The idea is as follows. We partition $V$ into blocks and store, for each vertex, only the block containing its partner. These labels do not determine the matching, but they split the matched vertices into small groups, each of which must have a perfect matching inside it. Whenever a partner is needed, we compute such a perfect matching by a fixed deterministic algorithm. The perfect matchings found this way may differ from those that were originally present, but together they always form a matching of the same size. To augment the matching, we need to find an augmenting path when the partner of a vertex is available only through such queries. We give a test of whether the matching is maximum that uses $O(n)$ bits and no record of blossoms; if the matching is maximum, the test identifies a set of vertices witnessing equality in the Tutte--Berge formula. We then recover an augmenting path two edges at a time, by repeating the test on induced subgraphs. The small matching problems are solved recursively, and the exponent in our bound on the running time depends only on the depth of the recursion, not on how much the instances shrink. In particular, a single level of recursion with $b_1=\lceil\log n\rceil$ already gives an algorithm using $O(n\log\log n)$ bits.

\section{Preliminaries}

Logarithms are to base~2. We write $\ilog{k}n$ for the $k$-fold iterated logarithm and $\log^*n$ for the smallest nonnegative integer $k$ with $\ilog{k}n\le1$. A path has no repeated vertices. All choices in our algorithms, such as the choice of an edge or a vertex with some property, are made deterministically, for example by taking the first one in the order of vertex numbers; this is essential, since the same subproblem must always give the same output. Let $M$ be a matching of $G$. A vertex is \emph{covered} by $M$ if it is an endpoint of an edge of $M$, and \emph{free} otherwise. For a covered vertex $v$, let $M(v)$ be its partner. For $U\subseteq V$, let $G[U]$ be the subgraph induced by $U$, and let $M_U=\{\{u,w\}\in M:u,w\in U\}$ be the restriction of $M$ to $U$, which consists of the edges of $M$ with both endpoints in $U$; a vertex of $U$ whose partner lies outside $U$ is free with respect to $M_U$. An \emph{augmenting path} with respect to $M$ is a path between two distinct free vertices whose edges alternate between $E\setminus M$ and $M$. By Berge's theorem~\cite{Ber57}, $M$ is maximum if and only if no augmenting path exists. Let $\nu(G)$ be the maximum size of a matching of $G$. For $S\subseteq V$, let $\odd(G-S)$ be the number of connected components of $G-S$ with an odd number of vertices. The Tutte--Berge formula~\cite{LP86} states that
\[
n-2\nu(G)=\max_{S\subseteq V}\bigl(\odd(G-S)-|S|\bigr).
\]
We use the easy inequality $n-2|M|\ge \odd(G-S)-|S|$ for every matching $M$ and every $S\subseteq V$, which holds because every odd component of $G-S$ contains a vertex that is free or matched into $S$. Moreover, if $M$ is maximum, equality holds for some $S\subseteq V$.

\section{A coarse representation of matchings}\label{sec:coarse}

We first describe our representation of a matching of $G$. In Section~\ref{sec:rec}, the same representation is applied recursively to smaller graphs. Let $b\ge1$. We partition $V$ into $2b$ \emph{blocks} of consecutive vertices as follows. For $1\le k\le n$ let $\blk(v_k)=\lceil 2bk/n\rceil$, and for $1\le i\le 2b$ let $V_i=\{v\in V:\blk(v)=i\}$ be the $i$th block. Thus $\blk(v)$ is the index of the block containing $v$, and $|V_i|\le\lceil n/(2b)\rceil$. Some blocks may be empty if $2b>n$. We use $2b$ rather than $b$ blocks because each subproblem below involves at most two blocks and thus has at most $2\lceil n/(2b)\rceil\le n/b+2$ vertices, while the labels need only one more bit.

Instead of storing a matching $M$ explicitly, we store for each vertex only the index of the block containing its partner, or $0$ if the vertex is free. This uses $\lceil\log(2b+1)\rceil$ bits per vertex instead of $\Theta(\log n)$ bits. These labels do not determine $M$. For $i<j$, they only tell which vertices of $V_i$ are matched into $V_j$ and which vertices of $V_j$ are matched into $V_i$; these two sets are matched to each other. The vertices of $V_i$ labeled $i$ are matched among themselves. In both cases, any perfect matching of the corresponding subgraph can be used in place of the corresponding part of $M$, since the result is still a matching of the same size. When the partner of a vertex is needed, we therefore compute such a perfect matching on demand. For $i<j$, we keep only the edges between the two sets, since an edge inside one of them would join two vertices of the same block $V_i$, whose labels would then be $i$ rather than $j$. The following definitions make this precise.

\begin{definition}
A \emph{labeling} is a map $\lambda\colon V\to\{0,1,\dots,2b\}$. For $1\le i,j\le 2b$, let $X_{ij}=\{v\in V_i:\lambda(v)=j\}$. For $1\le i\le j\le 2b$, we define the graph $K_{ij}$ as follows. If $i=j$, let $K_{ii}=G[X_{ii}]$. If $i<j$, let $K_{ij}$ be the bipartite graph with vertex set $X_{ij}\cup X_{ji}$ whose edges are the edges of $G$ between $X_{ij}$ and $X_{ji}$. The labeling is \emph{valid} if $K_{ij}$ has a perfect matching for all $i\le j$.
\end{definition}

Fix a deterministic algorithm $\cA$ computing a maximum matching of a graph. For a valid labeling $\lambda$, let $M_\lambda=\bigcup_{i\le j}\cA(K_{ij})$. Since $\cA$ is deterministic, repeated runs on the same subgraph return the same perfect matching, so $M_\lambda$ is well defined. Figure~\ref{fig:coarse} shows an example of a labeling, the graphs $K_{ij}$, and the choice of $M_\lambda$. The following lemma shows that a valid labeling indeed represents a matching, and that for every matching $M$ there is a valid labeling representing a matching that covers the same vertices as $M$, although it need not be $M$ itself.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.62cm,
  v/.style={circle,draw,fill=white,inner sep=0pt,minimum size=17pt,font=\footnotesize},
  hl/.style={v,fill=gray!30},
  lab/.style={font=\footnotesize,text=black!75},
  blkbox/.style={draw,rounded corners=3pt,black!50},
  mat/.style={line width=1.1pt},
  alt/.style={line width=1.1pt,dashed,blue!70!black},
  oth/.style={black!30}]
% vertex positions: V_1, V_3 on the left, V_2, V_4 on the right
\foreach \k/\y in {1/0,2/-1.3,3/-2.6,7/-4.4,8/-5.7,9/-7.0}{\coordinate (p\k) at (0,\y);}
\foreach \k/\y in {4/0,5/-1.3,6/-2.6,10/-4.4,11/-5.7,12/-7.0}{\coordinate (p\k) at (4.6,\y);}
% block boxes and names
\foreach \i/\top/\bot in {1/0/-2.6,3/-4.4/-7.0}{
  \draw[blkbox] (-0.85,\top+0.6) rectangle (0.4,\bot-0.6);
  \node[font=\small] at (-1.35,{(\top+\bot)/2}) {$V_{\i}$};}
\foreach \i/\top/\bot in {2/0/-2.6,4/-4.4/-7.0}{
  \draw[blkbox] (4.2,\top+0.6) rectangle (5.45,\bot-0.6);
  \node[font=\small] at (5.95,{(\top+\bot)/2}) {$V_{\i}$};}
% other edges of G
\draw[oth,line width=0.8pt] (p2) to[out=-25,in=25,looseness=2.2] (p3); \draw[oth,line width=0.8pt] (p5)--(p7); \draw[oth,line width=0.8pt] (p8)--(p11);
\draw[oth,line width=0.8pt] (p10) to[out=200,in=160,looseness=1.6] (p12);
% alternative perfect matching of K_12
\draw[alt] (p1)--(p5); \draw[alt] (p2)--(p4);
% the matching M
\foreach \a/\b in {1/4,2/5,3/10,6/9}{\draw[mat] (p\a)--(p\b);}
\draw[mat] (p7) to[out=-25,in=25,looseness=2.2] (p8);
% vertices
\foreach \k in {3,6,7,8,9,10,11,12}{\node[v] at (p\k) {$v_{\k}$};}
\foreach \k in {1,2,4,5}{\node[hl] at (p\k) {$v_{\k}$};}
% labels (block of the partner)
\foreach \k/\l in {1/2,2/2,3/4,7/3,8/3,9/2}{\node[lab] at ($(p\k)+(-0.55,0)$) {\l};}
\foreach \k/\l in {4/1,5/1,6/3,10/1,11/0,12/0}{\node[lab] at ($(p\k)+(0.55,0)$) {\l};}
\end{tikzpicture}
\caption{The coarse representation with $2b=4$ blocks. The number next to each vertex is its label, the index of the block containing its partner ($0$ if the vertex is free). Thick solid edges form a matching $M$, and thin gray edges are other edges of $G$. The shaded vertices form $X_{12}=\{v_1,v_2\}$ and $X_{21}=\{v_4,v_5\}$, the two sides of $K_{12}$. A partner query for $v_1$ runs $\cA$ on $K_{12}$ and may return the dashed perfect matching instead of the solid one. The graph $K_{33}$ is induced by $X_{33}=\{v_7,v_8\}$. The edge $\{v_2,v_3\}$ belongs to no $K_{ij}$, since $v_2\in X_{12}$ and $v_3\in X_{14}$.}
\label{fig:coarse}
\end{figure}

\begin{lemma}\label{lem:coarse}
\begin{enumerate}[label=(\alph*),nosep]
\item For every valid labeling $\lambda$, $M_\lambda$ is a matching covering exactly the vertices $v$ with $\lambda(v)\ge1$, and $\lambda(v)=\blk(M_\lambda(v))$ for every such $v$.
\item For every matching $M$, the labeling $\lambda_M$ with $\lambda_M(v)=\blk(M(v))$ for covered $v$ and $\lambda_M(v)=0$ otherwise is valid, and $|M_{\lambda_M}|=|M|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sets $X_{ij}$ are pairwise disjoint, so the vertex sets of the graphs $K_{ij}$ are pairwise disjoint, and their union is the set of vertices with nonzero labels. Since $\cA(K_{ij})$ is a perfect matching of $K_{ij}$, the union $M_\lambda$ is a matching covering exactly these vertices. If $v\in X_{ij}$, its partner lies in $X_{ji}\subseteq V_j$, because for $i\ne j$ every edge of $K_{ij}$ (or $K_{ji}$) joins $X_{ij}$ and $X_{ji}$; hence $\blk(M_\lambda(v))=j=\lambda(v)$. (b) If $v\in V_i$ and $\lambda_M(v)=j$, then $M(v)\in V_j$ and $\lambda_M(M(v))=i$, so $M(v)\in X_{ji}$. Hence every edge of $M$ joins $X_{ij}$ and $X_{ji}$ for some $i,j$, and it is an edge of $K_{ii}$ if $i=j$ and of $K_{\min(i,j),\max(i,j)}$ otherwise. Thus $M$ restricts to a perfect matching of each $K_{ij}$. By (a), $M_{\lambda_M}$ covers the same vertices as $M$.
\end{proof}

Given $\lambda$ as an array of $n\lceil\log(2b+1)\rceil$ bits, a \emph{partner query} for a vertex $v$ returns $M_\lambda(v)$, or the special symbol $\bot$, meaning that $v$ is free, if $\lambda(v)=0$. If $v\in V_i$ and $\lambda(v)=j\ge1$, it runs $\cA$ on $K_{\min(i,j),\max(i,j)}$ and reports the other endpoint of the output edge containing $v$; the output is not stored. We do not store the graphs $K_{ij}$ either. Since $v\in X_{ij}$ if and only if $\blk(v)=i$ and $\lambda(v)=j$, membership in $X_{ij}$ is tested in constant time using the label array, and the vertices of $K_{ij}$ are listed by scanning the blocks $V_i$ and $V_j$. Whether two vertices of $K_{ij}$ are adjacent in $K_{ij}$ is decided by one adjacency test in $G$, together with a comparison of their blocks if $i<j$. Thus $K_{ij}$ is given to $\cA$ implicitly by $i$, $j$, and access to $\lambda$, and it has at most $|V_i|+|V_j|\le n/b+2$ vertices.

\section{Augmentation with a partner oracle}\label{sec:aug}

In the coarse representation the current matching $M$ is available only through partner queries. In this section we show how to find an augmenting path in this situation with $O(n)$ additional bits. We assume a \emph{partner oracle} for $M$, which returns $M(v)$ for a covered vertex $v$ and $\bot$ for a free vertex. We count each call of the oracle as one step and do not count its internal workspace. For $U\subseteq V$, a partner oracle for $M_U$ is obtained by answering $\bot$ whenever $M(v)\notin U$. We first give a test of whether $M$ is maximum and then use it to recover an augmenting path.

\subsection{Testing whether a matching is maximum}

Edmonds' algorithm~\cite{Edm65} finds an augmenting path by growing alternating trees from the free vertices, classifying vertices as outer (even) or inner (odd). When an edge joins outer vertices of two different trees, the paths from the two roots together with this edge form an augmenting path. When an edge joins two outer vertices of the same tree, it contracts the resulting odd cycle (a blossom), and all its vertices become outer. Standard implementations use $\Theta(n\log n)$ bits to keep track of the contracted blossoms. Our test has a more modest goal: it only decides whether $M$ is maximum and does not construct an augmenting path, which is recovered separately in Section~\ref{sec:path}. This allows us to avoid recording blossoms. The test grows the outer and inner sets as in Edmonds' algorithm but never contracts anything. Instead, an inner vertex $a$ becomes outer as soon as its partner $M(a)$ can be reached from a free vertex by moves that do not pass through $a$; this reachability is recomputed from scratch whenever needed. When no further move is possible, the answer is read off from the components formed by the outer vertices: if $M$ is maximum, the final inner set is a set $S$ attaining the maximum in the Tutte--Berge formula, and this is recognized from these components.

Let $F$ be the set of free vertices. The test maintains a partition of $V$ into \emph{outer} vertices $\Vout$, \emph{inner} vertices $\Vin$, and \emph{unvisited} vertices $\Vnew$. Initially $\Vout=F$, $\Vin=\emptyset$ and $\Vnew=V\setminus F$. Throughout the test, $\Vnew$ is a union of edges of $M$ (that is, it contains $M(v)$ for each $v\in\Vnew$), and the partner of each inner vertex is outer. The moves mentioned above are described by the following directed graph. For $J\subseteq\Vin$, let $H(J)$ be the directed graph on $\Vout$ with an arc $x\to y$ for every edge $\{x,y\}\in E$ with $x,y\in\Vout$, and an arc $x\to M(y)$ for every edge $\{x,y\}\in E$ with $x\in\Vout$ and $y\in J$. The first kind of arc gives both orientations of every edge of $G[\Vout]$, and the second kind steps across an inner vertex $y$ to its partner. A directed path in $H(J)$ need not correspond to an alternating path in $G$; we use reachability in $H(J)$ only to decide which inner vertices become outer. We write $F\reach x$ in $H(J)$ if $x$ is reachable from some vertex of $F$, where paths of length zero are allowed. The test is shown in Algorithm~\ref{alg:test}.

The promote move is motivated by the Tutte--Berge formula. Suppose that $M$ is maximum, and let $S$ be a set attaining the maximum in the formula. If an inner vertex $a$ belongs to $S$, then its partner lies in an odd component of $G-S$ that contains no free vertex, and, as we show in the proof of Lemma~\ref{lem:test}, this component can be entered only through $a$. Hence a vertex whose partner can be reached without passing through it does not belong to $S$, and it can safely be made outer. In this way the inner vertices that remain at the end form such a set $S$.

\begin{algorithm}[t]
\caption{$\Test(G,M)$: testing whether $M$ is maximum}\label{alg:test}
\KwIn{a graph $G=(V,E)$ in read-only memory and a partner oracle for a matching $M$}
\KwOut{whether $M$ is maximum}
\tcp{$F$ is the set of vertices that are free with respect to $M$; it is not stored, and membership in $F$ is decided by the oracle}
$\Vout\leftarrow F$; $\Vin\leftarrow\emptyset$; $\Vnew\leftarrow V\setminus F$\;
\While{true}{
  \uIf(\tcp*[f]{grow}){some edge $\{x,y\}\in E$ has $x\in\Vout$ and $y\in\Vnew$}{
    move $y$ to $\Vin$ and $M(y)$ to $\Vout$\;
  }
  \uElseIf(\tcp*[f]{promote}){some $a\in\Vin$ satisfies $F\reach M(a)$ in $H(\Vin\setminus\{a\})$}{
    move $a$ to $\Vout$\;
  }
  \lElse{\textbf{break}}
}
\Return \emph{maximum} if every connected component of $G[\Vout]$ contains at most one vertex of $F$, and \emph{not maximum} otherwise\;
\end{algorithm}

For example, let $G$ have vertices $f,a,b,c,d$ and edges $\{f,a\},\{a,b\},\{b,c\},\{c,d\},\{b,d\}$, and let $M=\{\{a,b\},\{c,d\}\}$, so that $f$ is the only free vertex. Two grow moves make, say, $a$ and $c$ inner and $b$ and $d$ outer. The vertex $c$ is promoted, since its partner $d$ is reached by $f\to b\to d$ without passing through $c$; here $f\to b$ is an arc of the second kind across $a$, and $b\to d$ is an arc of the first kind. The vertex $a$ cannot be promoted, since $f$ is adjacent only to $a$ and thus has no outgoing arc in $H(\Vin\setminus\{a\})$. At the end, $\Vout=\{f,b,c,d\}$ and $\Vin=\{a\}$, and the components $\{f\}$ and $\{b,c,d\}$ of $G[\Vout]$ contain at most one free vertex each, so the test returns \emph{maximum}. Indeed, $\odd(G-\{a\})-|\{a\}|=2-1=1=|F|$. Each move keeps the properties of the partition stated above and increases $|\Vout|$, so there are at most $n$ moves. The following lemma shows that the test is correct.

\begin{lemma}\label{lem:test}
Algorithm~\ref{alg:test} correctly decides whether $M$ is maximum. It takes $O(n^5)$ time, counting each adjacency test and each oracle call as one step, and uses $O(n)$ bits besides the oracle.
\end{lemma}

\begin{proof}
\emph{If $M$ is maximum, the test returns maximum.} Assume that $M$ is maximum, and fix $S\subseteq V$ attaining the maximum in the Tutte--Berge formula, so that $|F|=n-2|M|=\odd(G-S)-|S|$. Every odd component $C$ of $G-S$ contains a vertex that is not matched inside $C$, that is, a vertex that is free or matched into $S$. There are at most $|F|+|S|$ such vertices in total, so equality forces the following: every odd component $C$ contains exactly one such vertex, which we denote by $r(C)$; every free vertex is $r(C)$ for some odd component $C$; and every vertex of $S$ is matched to $r(C)$ for some odd component $C$.

We claim that throughout the test, (1) $\Vout$ is contained in the union of the odd components of $G-S$, and (2) $r(C)\in\Vout$ for every odd component $C$ that meets $\Vout$. Both hold initially, since $\Vout=F$. Consider a grow move along an edge $\{x,y\}$ with $x\in C\cap\Vout$ and $y\in\Vnew$. If $y\in S$, then $M(y)=r(C')$ for some odd component $C'$, and the claim holds after adding $M(y)$. Otherwise $y\in C$, since $y$ is adjacent to $x$. By~(2), $r(C)\in\Vout$, so $y\ne r(C)$, and hence $M(y)\in C$. Now consider a promote move of $a\in\Vin$. We show that $a\notin S$. Suppose $a\in S$, and let $C$ be the odd component with $M(a)=r(C)$. Then $C$ contains no free vertex, since its only vertex not matched inside $C$ is matched to $a$. We show that no arc of $H(\Vin\setminus\{a\})$ enters $C$ from outside, so that $M(a)$ is not reachable from $F$, a contradiction. An arc $x\to y$ of the first kind joins two adjacent vertices outside $S$ by~(1), so they lie in the same component. An arc $x\to M(y)$ of the second kind with $y\notin S$ joins vertices in the component of $y$, since $x$ and $M(y)\in\Vout$ are adjacent to $y$ and lie outside $S$ by~(1). An arc $x\to M(y)$ with $y\in S\setminus\{a\}$ ends at $r(C')$ for an odd component $C'\ne C$. Hence $a\notin S$, so $a$ lies in the component of its partner $M(a)\in\Vout$, and the claim holds after the move. When the test stops, every component of $G[\Vout]$ is contained in a single odd component $C$ of $G-S$ by~(1), and it contains at most one free vertex, namely $r(C)$. Hence the test returns \emph{maximum}.

\emph{If the test returns maximum, $M$ is maximum.} Throughout the test, every vertex of $\Vout$ satisfies $F\reach v$ in $H(\Vin)$. This holds initially. A grow move adds the vertex $M(y)$, which is reached by the arc $x\to M(y)$. When $a$ is promoted, each arc $x\to M(a)$ of the second kind through $a$ disappears, but it is replaced by the arcs $x\to a$ and $a\to M(a)$ of the first kind, and $a$ itself is reached through $M(a)$. Now consider the sets at the end of the test, and let $B=F\cup\{M(a):a\in\Vin\}$. Thus $B$ consists of the vertices of $\Vout$ that are not matched to another vertex of $\Vout$, and every vertex of $\Vout\setminus B$ is matched inside its component of $G[\Vout]$. We show that every component $C$ of $G[\Vout]$ contains exactly one vertex of $B$. If $C$ contains a free vertex, let $v$ be this vertex and consider the path of length zero consisting of $v$. Otherwise, take a vertex of $C$ and a path from $F$ to it in $H(\Vin)$, and let $v$ be the first vertex of the path in $C$; since arcs of the first kind do not leave a component of $G[\Vout]$ and the path does not start in $C$, the vertex $v$ is entered by an arc of the second kind, so $v=M(a')$ for some $a'\in\Vin$. In both cases $v\in B$, and the part of the path up to $v$ meets $C$ only at $v$. Suppose that $C$ contains another vertex of $B$. Since the test returned \emph{maximum}, $C$ contains at most one free vertex, and if it contains one, it is $v$; hence the other vertex is $M(a)$ for some $a\in\Vin$ with $M(a)\ne v$. The part of the path up to $v$ does not use an arc through $a$, because such an arc would enter $C$ at $M(a)$, which is not on this part. From $v$ the vertex $M(a)$ is reached inside $C$ by arcs of the first kind. Hence $F\reach M(a)$ in $H(\Vin\setminus\{a\})$, and $a$ could be promoted, a contradiction. Consequently, every component of $G[\Vout]$ consists of one vertex of $B$ and pairs of matched vertices, so it is odd. Since no grow move is possible, no edge joins $\Vout$ and $\Vnew$, so the components of $G[\Vout]$ are components of $G-\Vin$. Hence $\odd(G-\Vin)\ge|B|=|F|+|\Vin|$, and the easy inequality for a maximum matching $M^*$ gives $n-2|M^*|\ge \odd(G-\Vin)-|\Vin|\ge|F|=n-2|M|$. Thus $M$ is maximum.

\emph{Resources.} The partition is stored in two bits per vertex, and membership in $F$ is decided by one oracle call. To decide whether $F\reach M(a)$ in $H(\Vin\setminus\{a\})$, we mark the free vertices in an $n$-bit vector and repeatedly scan all pairs $(x,y)$ with $x$ marked and $\{x,y\}\in E$, marking $y$ if $y\in\Vout$ and $M(y)$ if $y\in\Vin\setminus\{a\}$, until no new vertex is marked. This takes at most $n$ scans of $O(n^2)$ steps each. Each move is preceded by at most $n$ such reachability computations, and there are at most $n$ moves, so the total time is $O(n^5)$. The components of $G[\Vout]$ are examined one at a time by the same marking procedure. Thus a constant number of $n$-bit vectors and $O(\log n)$ bits of counters suffice.
\end{proof}

\subsection{Recovering an augmenting path}\label{sec:path}

The test only tells whether an augmenting path exists. We now recover one by testing induced subgraphs. The idea is to fix the two ends $s$ and $t$ of an augmenting path, and then to extend a prefix of the path from $s$ by two edges at a time, always checking with the test that the remaining vertices still contain an augmenting path to $t$. The vertices of the prefix are deleted, so the path never revisits a vertex. In the following, $\Test(G[U],M_U)$ denotes Algorithm~\ref{alg:test} applied to the graph $G[U]$ and the matching $M_U$, using the partner oracle for $M_U$ described at the beginning of this section. The procedure is shown in Algorithm~\ref{alg:path}.

\begin{algorithm}[t]
\caption{Recovering an augmenting path}\label{alg:path}
\KwIn{a graph $G=(V,E)$ in read-only memory and a partner oracle for a matching $M$}
\KwOut{\emph{maximum}, or the edges of an augmenting path in order}
\tcp{$F$ is the set of vertices that are free with respect to $M$}
\lIf{$\Test(G,M)$ returns \emph{maximum}}{\Return \emph{maximum}}
find free vertices $s\ne t$ such that $\Test(G[U],M_U)$ returns \emph{not maximum} for $U=(V\setminus F)\cup\{s,t\}$\;\nllabel{alg:pair}
\While{$\{s,t\}\notin E$}{
  find $y\in U\setminus\{s,t\}$ with $\{s,y\}\in E$ such that $\Test(G[U'],M_{U'})$ returns \emph{not maximum} for $U'=U\setminus\{s,y\}$\;\nllabel{alg:extend}
  $z\leftarrow M(y)$; output the edges $\{s,y\}$ and $\{y,z\}$\;\nllabel{alg:partner}
  $U\leftarrow U\setminus\{s,y\}$; $s\leftarrow z$\;\nllabel{alg:remove}
}
output the edge $\{s,t\}$\;
\end{algorithm}

\begin{lemma}\label{lem:path}
Given a partner oracle for a matching $M$ of $G$, Algorithm~\ref{alg:path} decides whether $M$ is maximum and, if it is not, outputs the edges of an augmenting path in order along the path. It takes $O(n^7)$ time, counting each adjacency test and each oracle call as one step, and uses $O(n)$ bits besides the oracle.
\end{lemma}

\begin{proof}
If $M$ is maximum, the first test says so by Lemma~\ref{lem:test}. Otherwise there is an augmenting path, with free endpoints $s$ and $t$, say. It lies in $G[U]$ for $U=(V\setminus F)\cup\{s,t\}$, and $M_U=M$ restricted to $U$ contains all edges of $M$, so $\Test(G[U],M_U)$ returns \emph{not maximum}. Hence line~\ref{alg:pair} finds a pair. We show that the following invariant holds at the start of each iteration of the loop: the only free vertices of $G[U]$ with respect to $M_U$ are $s$ and $t$, and $M_U$ is not maximum in $G[U]$. It holds after line~\ref{alg:pair}. By Berge's theorem, the invariant means that $G[U]$ contains an augmenting path with respect to $M_U$, and its endpoints must be $s$ and $t$. If $\{s,t\}\in E$, then $\{s,t\}$ itself completes the path. Otherwise let $s,y,z,\dots,t$ be an augmenting path in $G[U]$. Then $y\ne t$, $y$ is covered, $z=M(y)\in U$, and $z,\dots,t$ is an augmenting path in $G[U\setminus\{s,y\}]$, whose free vertices are $z$ and $t$. Hence line~\ref{alg:extend} finds a suitable $y$. Conversely, for any $y$ found in line~\ref{alg:extend}, the partner $z=M(y)$ lies in $U$, the free vertices of $G[U\setminus\{s,y\}]$ are $z$ and $t$, and the test guarantees an augmenting path from $z$ to $t$ avoiding $s$ and $y$. So the invariant holds after the update, and prefixing $s,y,z$ to such a path gives an augmenting path in $G[U]$. The edge $\{s,y\}$ is not in $M$, since $s$ is free in $G[U]$, and $\{y,z\}$ is in $M$. By induction, the output edges form an alternating path from a free vertex to $t$; it is a path because each vertex is deleted from $U$ once it is passed. Hence it is an augmenting path with respect to $M$.

There are $O(n^2)$ tests in line~\ref{alg:pair}, and at most $n$ tests in each of at most $n/2$ iterations of line~\ref{alg:extend}. By Lemma~\ref{lem:test}, the time is $O(n^7)$. We store $U$ as an $n$-bit vector and represent the set $U\setminus\{s,y\}$ tested in line~\ref{alg:extend} by $U$ and the two indices $s$ and $y$. Together with the space of Lemma~\ref{lem:test}, this uses $O(n)$ bits.
\end{proof}

\section{The recursive algorithm}\label{sec:rec}

We now combine the coarse representation with Algorithm~\ref{alg:path}. At each depth of a recursion the current matching is stored as a valid labeling, and Algorithm~\ref{alg:path} is run with partner queries answered by calls to the next depth. When it outputs an augmenting path, we update the labeling along the path. At the deepest depth the matching is stored explicitly.

\paragraph{Instances} An \emph{instance} is a graph $H$ whose vertices are numbered $1,\dots,m$; the algorithm accesses it only through $m$ and adjacency tests between vertex numbers. The instance at depth $0$ is $G$. An instance at depth $d\ge1$ is a graph $K_{ij}$ defined, as in Section~\ref{sec:coarse}, by the labeling of the active instance at depth $d-1$, with its vertices numbered in the order of the instance at depth $d-1$. For each depth we store the indices $i,j$ and the number $m$ of vertices in $O(\log n)$ bits. The number $k$ of a vertex in an instance at depth $d$ is translated into its number in the instance at depth $d-1$ by scanning the vertices of the latter in order and counting those that belong to $X_{ij}\cup X_{ji}$, which is decided by computing their blocks and reading their labels. This takes $O(n)$ time and $O(\log n)$ bits. Translating two vertex numbers through all depths and checking, for $i<j$, that the two vertices lie in different blocks at each depth, an adjacency test in an instance at depth $d$ is reduced to one adjacency test in $G$ in $O(dn)$ time. Translations in the opposite direction are done by the same scans.

\paragraph{One level} Let $0\le d<h$. The algorithm $\Match_d$ for an instance $H$ with $m$ vertices at depth $d$ is shown in Algorithm~\ref{alg:match}, where the blocks are defined with $b=b_{d+1}$ and the subgraphs $K_{ij}$ are taken with respect to the current labeling $\lambda$. It reports the edges of a maximum matching of $H$ one at a time to its caller, which handles each edge as soon as it is reported; for $d=0$ the edges are written to the output. A partner query for a vertex $v$ with $\lambda(v)=j\ge1$ in block $V_i$ runs $\Match_{d+1}$ on $K_{\min(i,j),\max(i,j)}$ and returns the other endpoint of the reported edge containing $v$; we translate $v$ into its number in $K_{\min(i,j),\max(i,j)}$ once before the run and the partner back afterwards. Since $\Match_{d+1}$ is deterministic, the matching $M_\lambda$ is well defined.

\begin{algorithm}[t]
\caption{$\Match_d$ for an instance $H$ at depth $d<h$}\label{alg:match}
\KwIn{an instance $H$ with $m$ vertices}
\KwOut{the edges of a maximum matching of $H$, reported one at a time}
$\lambda(v)\leftarrow0$ for all vertices $v$ of $H$\tcp*{the empty matching}
\While{true}{
  $\lambda'\leftarrow\lambda$\;
  run Algorithm~\ref{alg:path} on $H$ with partner queries for $M_\lambda$ answered by $\Match_{d+1}$\;
  \ForEach(\tcp*[f]{as soon as it is output; not stored}){edge $\{u,w\}$ output by Algorithm~\ref{alg:path}}{
    \lIf(\tcp*[f]{a new matching edge}){it is the 1st, 3rd, 5th, \dots\ edge}{$\lambda'(u)\leftarrow\blk(w)$; $\lambda'(w)\leftarrow\blk(u)$}
  }
  \lIf{Algorithm~\ref{alg:path} returned \emph{maximum}}{\textbf{break}}
  $\lambda\leftarrow\lambda'$\;
}
\ForEach{$1\le i\le j\le 2b$}{run $\Match_{d+1}$ on $K_{ij}$ and report its edges\;}
\end{algorithm}

When Algorithm~\ref{alg:path} outputs an augmenting path $P$, its edges in odd positions are exactly the new edges of the matching $M'=M_\lambda\triangle E(P)$, where $E(P)$ is the set of edges of $P$ and $\triangle$ denotes the symmetric difference. Every vertex of $P$ is an endpoint of exactly one new edge, and vertices outside $P$ keep their partners. Hence, by Lemma~\ref{lem:coarse}(a), we have $\lambda'=\lambda_{M'}$ after the path has been output, which is valid by Lemma~\ref{lem:coarse}(b), and $|M_{\lambda'}|=|M_\lambda|+1$. All partner queries during the run refer to $\lambda$, which is not modified; this is why the second array $\lambda'$ is needed.

\paragraph{The deepest level} At depth $h$, the algorithm $\Match_h$ stores the partner of each vertex of an instance with $m$ vertices explicitly in an array $\pi$ of $m$ entries of $\lceil\log(m+1)\rceil$ bits, where $0$ means that the vertex is free. It repeatedly runs Algorithm~\ref{alg:path} with $\pi$ as the partner oracle, and reports the edges of $\pi$ when the matching is maximum. A second array is avoided by updating $\pi$ during the run. After computing $z=\pi(y)$ in line~\ref{alg:partner} of Algorithm~\ref{alg:path}, we set $\pi(s)\leftarrow y$, $\pi(y)\leftarrow s$ and $\pi(z)\leftarrow0$, and at the end we set $\pi(s)\leftarrow t$ and $\pi(t)\leftarrow s$. After line~\ref{alg:remove}, the set $U$ no longer contains $y$ or the previous value of $s$. All later tests examine only vertices of $U$. For these vertices the updated array gives the same answers as the oracle for the restriction of the old matching to $U$, in which $z$ is free because $y\notin U$. Hence the run is the same as with the old matching, and at the end $\pi$ stores the matching augmented along the path.

Figure~\ref{fig:recursion} illustrates the recursion. We run $\Match_0$ on $G$. We now prove Theorem~\ref{thm:main} by bounding the space and the time of this algorithm. Since at most one instance per depth is active at any time, the space adds up over the depths, whereas the time multiplies.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=3pt,minimum height=0.75cm,align=center,font=\small,fill=gray!8},
  ann/.style={font=\footnotesize,anchor=west,align=left},
  call/.style={-{Stealth[length=2mm]},thick}]
\node[box,minimum width=5.6cm] (d0) at (0,0) {depth $0$: $G$, $n$ vertices};
\node[box,minimum width=4.4cm] (d1) at (0,-1.5) {depth $1$: $\le n/B_1+4$ vertices};
\node[box,minimum width=2.8cm] (d2) at (0,-3.0) {depth $2$: $\le n/B_2+4$ vertices};
\node (dd) at (0,-4.1) {$\vdots$};
\node[box,minimum width=1.9cm] (dt) at (0,-5.2) {depth $h$};
\draw[call] (d0)--node[left,font=\scriptsize]{$\mathrm{poly}(n)$ calls} (d1);
\draw[call] (d1)--node[left,font=\scriptsize]{$\mathrm{poly}(n)$ calls} (d2);
\draw[call] (d2)--(dd); \draw[call] (dd)--(dt);
\node[ann] at (3.2,0) {labels: $2n\lceil\log(b_1+1)\rceil+O(n)$ bits};
\node[ann] at (3.2,-1.5) {labels: $2\lceil n/B_1\rceil\lceil\log(b_2+1)\rceil+O(n/B_1)$};
\node[ann] at (3.2,-3.0) {labels: $2\lceil n/B_2\rceil\lceil\log(b_3+1)\rceil+O(n/B_2)$};
\node[ann] at (3.2,-5.2) {explicit matching: $\lceil n/B_h\rceil\lceil\log n\rceil+O(n/B_h)$};
\end{tikzpicture}
\caption{The recursion. An instance at depth $d\ge1$ is a graph $K_{ij}$ defined by the labeling of the active instance at depth $d-1$. At any time at most one instance per depth is active, so the space (right) adds up over the depths. An instance at depth $d$ calls the algorithm of the next depth polynomially many times, one call at a time, so the time multiplies and is $n^{O(h)}$. The extra bit per label caused by doubling the number of blocks is included in the $O(\cdot)$ terms, and the additive $O(\log n)$-bit overhead at each depth is omitted.}
\label{fig:recursion}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Correctness follows by induction from the deepest depth, using Lemma~\ref{lem:path}, Lemma~\ref{lem:coarse}, and the discussion above. Let $m_d$ be the maximum number of vertices of an instance at depth $d$. Then $m_0=n$ and $m_{d+1}\le m_d/b_{d+1}+2$, so $m_d\le n/B_d+4$ since $b_{d+1}\ge2$. An instance at depth $d<h$ stores two label arrays of $m_d\lceil\log(2b_{d+1}+1)\rceil\le m_d(\lceil\log(b_{d+1}+1)\rceil+1)$ bits each, the $O(m_d)$ bits of Lemma~\ref{lem:path}, and $O(\log n)$ bits for its description and the translations. The instance at depth $h$ uses $m_h\lceil\log(m_h+1)\rceil+O(m_h)+O(\log n)$ bits, where $\lceil\log(m_h+1)\rceil\le\lceil\log n\rceil+1$. Summing over the depths and using $m_d\le n/B_d+4$ gives the stated space bound; the additive terms caused by rounding contribute $O(\sum_{i=1}^{h}\log(b_i+1)+\log n)=O(h\log n)$ bits, so the coefficient of the main term is exactly~$2$.

For the time, let $T_d$ be the maximum running time of a call at depth $d$. A call at depth $d<h$ runs Algorithm~\ref{alg:path} at most $\lfloor m_d/2\rfloor+1$ times, including the final run that finds no augmenting path, and finally makes $O(b_{d+1}^2)=O(n^2)$ calls of $\Match_{d+1}$. By Lemma~\ref{lem:path}, each run of Algorithm~\ref{alg:path} performs $O(n^7)$ adjacency tests and partner queries. An adjacency test takes $O(1+dn)=O(n\log n)$ time, and a partner query takes $T_{d+1}+O(n)$ time. Hence there is an absolute constant $C$ with $T_d\le n^C(1+T_{d+1})$ for $d<h$, and similarly $T_h\le n^C$. Since $h\le\lceil\log n\rceil$, this gives $T_0\le(2n^C)^{h+1}=n^{O(h)}$.
\end{proof}

Corollary~\ref{cor:main} follows by choosing the parameters: one level with strong shrinking for~(i), $k-1$ levels with parameters given by iterated logarithms for~(ii), and parameters growing like a tower for~(iii).

\begin{proof}[Proof of Corollary~\ref{cor:main}]
We may assume that $n$ is sufficiently large. (i) Take $h=1$ and $b_1=\lceil\log n\rceil$. The first term is $2n\lceil\log(\lceil\log n\rceil+1)\rceil=2n\log\log n+O(n)$, and the other terms are $O(n)$. (ii) Take $h=k-1$ and $b_i=\lceil\ilog{h+1-i}n\rceil$ for $i=1,\dots,h$. The first term is $2n\log\ilog{k-1}n+O(n)=2n\ilog{k}n+O(n)$. For $i\ge2$, $B_{i-1}\ge\ilog{h+2-i}n$ and $\log(b_i+1)\le\ilog{h+2-i}n+1$, so the $i$th term is $O(n)$, and $\lceil n/B_h\rceil\lceil\log n\rceil=O(n)$ since $B_h\ge\log n$. (iii) Let $b_1=16$ and $b_{i+1}=2^{\lfloor B_i/2^i\rfloor}$, stopping at the first $h$ with $B_h\ge\log n$ and replacing $b_h$ by $\lceil\log n/B_{h-1}\rceil$ if it is larger; this keeps $B_h\ge\log n$ and does not change $h$. To bound $h$, we first consider the sequence without this final adjustment. By induction, $B_i\ge2^{2i+2}$ for all $i\ge1$, so $B_i/2^i\ge\sqrt{B_i}$. Hence $B_{i+1}=B_i\cdot2^{\lfloor B_i/2^i\rfloor}\ge2^{\sqrt{B_i}}$, and therefore $B_{i+2}\ge2^{2^{\sqrt{B_i}/2}}\ge2^{B_i}$ for $i\ge2$. Thus $B_i$ grows like a tower, and $h=O(\log^*n)$. For $1\le i<h$, the $(i+1)$st term of the first sum is at most $2\lceil n/B_i\rceil(B_i/2^i+1)\le n/2^{i-1}+O(n/B_i+\log n)$, so the first sum is $O(n)$, using $B_i\ge2^i$ and $h\log n=O(n)$. The remaining terms are also $O(n)$.
\end{proof}

\section{Remarks and open problems}

\paragraph{The factor 2} At depths $d<h$ it comes from the second label array, which is needed because partner queries during the search for a path refer to the old labeling. At the deepest depth the explicit partner array can be updated in place, as described above. It is open whether the labels can be updated in place as well.

\paragraph{Running time} We have not tried to optimize the polynomial in Corollary~\ref{cor:main}(i). For bipartite graphs, Algorithm~\ref{alg:path} can be replaced by a search for shortest augmenting paths that recomputes breadth-first layers as needed. Each layer can be computed by enumerating the matching edges one block pair at a time. By solving the block-pair subproblems with the Hopcroft--Karp algorithm and using their bound on the lengths of shortest augmenting paths~\cite{HK73}, one obtains a concrete bound such as $O(n^{4.5})$ time. We omit the details.

\paragraph{Open problems}
(1) Can a maximum matching be computed in polynomial time with $O(n)$ bits, even for bipartite graphs? (2) With $n^{1-\Omega(1)}$ bits~\cite{AM25}? (3) What about maximum-weight matching in dense graphs? For graphs with $O(n)$ edges, the algorithm of Gajulapalli~\cite{Gaj26} handles polynomially bounded integer costs, but for dense graphs its space bound is $\Theta(n\log n)$ in the worst case.

\section*{Declaration of generative AI and AI-assisted technologies}
The main ideas of this work were developed in conversations between the authors and two generative AI systems. Claude (Anthropic) proposed the coarse representation of matchings, its extension to general graphs, the recursive algorithm, and its analysis. Claude also drafted the manuscript and tested the algorithms on small random instances. ChatGPT (OpenAI) proposed the Tutte--Berge-based test for deciding whether a matching is maximum, the procedure for recovering an augmenting path, and the in-place update at the deepest level of recursion. ChatGPT also drafted parts of the manuscript, suggested revisions, and ran computational checks of the decision and path recovery procedures on small graphs.

This manuscript is preliminary. The authors have not yet completed their verification of the proofs and intend to revise the manuscript once that review is complete. The authors take responsibility for the content of this version.

\end{document}